\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\one}{\mathbf{1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Linear complementary equi-dual codes\\ and coordinate transpositions}
\hypersetup{pdftitle={Linear complementary equi-dual codes and coordinate transpositions},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
A linear code $C\subseteq F^n$ is called linear complementary equi-dual (LCED) if $F^n = C\oplus D$ for some code $D$ that is permutation equivalent to~$C^\perp$. Nikseresht, Namazi and Beygi Khormaei conjectured that $C$ is LCED unless the all-ones vector lies in $C\cap C^\perp$. We prove this over every field. Moreover, if $C$ is LCED, then the least number of coordinate transpositions that turn $C^\perp$ into a complement of $C$ is $\dim(C\cap C^\perp)$. We obtain the same result for arbitrary pairs of codes with complementary dimensions. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $F$ be a field and $n\ge1$. A \emph{code} of length $n$ is a subspace of $F^n$, and $C^\perp$ is the dual code of $C$ for the standard dot product $x\cdot y=\sum_i x_iy_i$. A permutation $\sigma\in S_n$ acts on $F^n$ by permuting the coordinates, and two codes $D$ and $D'$ are \emph{permutation equivalent} if $D' = \sigma D$ for some~$\sigma$. A pair $(C,D)$ of codes is a \emph{linear complementary pair} if $F^n = C\oplus D$. The code $C$ is a \emph{linear complementary dual} (LCD) code if $(C,C^\perp)$ is such a pair.

Nikseresht, Namazi and Beygi Khormaei~\cite{nnb} call $C$ \emph{linear complementary equi-dual} (LCED) if there is a linear complementary pair $(C,D)$ such that $D$ is permutation equivalent to~$C^\perp$. One reason to consider these codes is direct sum masking, a method against side channel and fault injection attacks. The security parameter of a linear complementary pair $(C,D)$ is $\min\{d(C),d(D^\perp)\}$, where $d$ is the minimum distance. If $D$ is permutation equivalent to $C^\perp$, then it has the largest possible value $d(C)$~\cite{nnb}.

Let $\one = (1,\dots,1)$. If $\one\in C\cap C^\perp$, then $\one\in C\cap\sigma C^\perp$ for all~$\sigma$, so $C$ is not LCED. Conjecture~1 of~\cite{nnb} states that the converse holds. It was proved in~\cite{nnb} for $\dim C\le2$, for $n-\dim C\le2$, and in several other cases. We prove it in general, and we determine how far $C^\perp$ is from a complement of~$C$.

\begin{theorem}\label{thm:lced}
Let $C$ be a code of length $n\ge1$ over a field~$F$.
\begin{enumerate}
\item[(a)] The code $C$ is LCED if and only if $\one\notin C\cap C^\perp$.
\item[(b)] If $C$ is LCED, then the least number $m$ of transpositions $\tau_1,\dots,\tau_m\in S_n$ such that $F^n = C\oplus\tau_1\cdots\tau_mC^\perp$ is $m = \dim(C\cap C^\perp)$.
\end{enumerate}
\end{theorem}

For $\dim(C\cap C^\perp) = 0$, part~(b) says that $C$ is an LCD code. By Proposition~3.2 of~\cite{nnb}, which was conditional on the conjecture, part~(a) has the following consequences.

\begin{corollary}
\begin{enumerate}
\item[(a)] If the characteristic of $F$ does not divide~$n$, then every code of length $n$ over $F$ is LCED.
\item[(b)] If $|F|>2$, then for every code $C$ there is a linear complementary pair $(C,D)$ such that $D$ is monomially equivalent to~$C^\perp$.
\end{enumerate}
\end{corollary}

Theorem~\ref{thm:lced} is the case $D = C^\perp$ of the next theorem, because $(C+C^\perp)^\perp = C\cap C^\perp$.

\begin{theorem}\label{thm:pair}
Let $C$ and $D$ be codes of length $n\ge1$ over a field $F$ with $\dim C+\dim D = n$.
\begin{enumerate}
\item[(a)] There is a $\sigma\in S_n$ with $F^n = C\oplus\sigma D$ if and only if $\one\notin C\cap D$ and $\one\notin(C+D)^\perp$.
\item[(b)] In this case, the least number $m$ of transpositions $\tau_1,\dots,\tau_m\in S_n$ such that $F^n = C\oplus\tau_1\cdots\tau_mD$ is $m = \dim(C\cap D)$.
\end{enumerate}
\end{theorem}

Conjecture~2 of~\cite{nnb} states that the sum of the entries of a $k\times k$ matrix $M$ is $-k$ if $M+P$ is singular for all permutation matrices~$P$. This was proved in the manuscript~\cite{pm}, which shows that all row sums or all column sums of $M$ are~$-1$. The argument there also changes a permutation by transpositions in order to increase a rank. Conjecture~1 is explicitly left out in~\cite{pm}.

\section{Proof}
Let $e_1,\dots,e_n$ be the standard basis of~$F^n$. We call a vector \emph{constant} if it is a multiple of~$\one$.

\begin{lemma}\label{lem:step}
Let $C,D\subseteq F^n$ be codes and let $\tau = (i\ j)$ be a transposition.
\begin{enumerate}
\item[(a)] We have $\dim(C\cap\tau D)\ge\dim(C\cap D)-1$.
\item[(b)] Suppose that there are $x\in C\cap D$ and $z\in(C+D)^\perp$ with $x_i\ne x_j$ and $z_i\ne z_j$. Then $\dim(C\cap\tau D) = \dim(C\cap D)-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $u\in F^n$ we have $\tau u = u-(u_i-u_j)(e_i-e_j)$. So $\tau$ fixes every $u$ with $u_i = u_j$. The vectors $u\in C\cap D$ with $u_i=u_j$ are therefore contained in $C\cap\tau D$, and they form a subspace of codimension at most~$1$ in $C\cap D$. This proves~(a).

In (b) let $u\in C\cap\tau D$. Then $\tau u\in D$. Since $z$ is orthogonal to $C$ and to~$D$, we get
\[
0 = z\cdot\tau u = z\cdot u-(u_i-u_j)(z_i-z_j) = -(u_i-u_j)(z_i-z_j).
\]
Hence $u_i = u_j$, so $u = \tau u\in D$. This shows that $C\cap\tau D$ is contained in the set of all $u\in C\cap D$ with $u_i = u_j$. This set does not contain $x$, so $\dim(C\cap\tau D)<\dim(C\cap D)$. Now use~(a).
\end{proof}

\begin{lemma}\label{lem:pair}
If $x,z\in F^n$ are not constant, then there are $i,j$ with $x_i\ne x_j$ and $z_i\ne z_j$.
\end{lemma}
\begin{proof}
Choose $a,b$ with $x_a\ne x_b$. If $z_a\ne z_b$, then we are done. Otherwise there is a $c$ with $z_c\ne z_a = z_b$. Since $x_a\ne x_b$, we have $x_c\ne x_a$ or $x_c\ne x_b$. So one of the pairs $(c,a)$ and $(c,b)$ has the required property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Each $\sigma\in S_n$ fixes $\one$ and preserves the dot product. So $\one\in C\cap D$ is equivalent to $\one\in C\cap\sigma D$, and $\one\in(C+D)^\perp = C^\perp\cap D^\perp$ is equivalent to $\one\in(C+\sigma D)^\perp$. If $F^n = C\oplus\sigma D$, then $C\cap\sigma D$ and $(C+\sigma D)^\perp$ are zero. This proves that the conditions in~(a) are necessary.

Now assume that $\one\notin C\cap D$ and $\one\notin(C+D)^\perp$, and let $h = \dim(C\cap D)$. We show by induction on $h$ that $F^n = C\oplus\tau_1\cdots\tau_hD$ for suitable transpositions. For $h=0$ this holds since $\dim C+\dim D = n$. Let $h\ge1$. We have
\[
\dim(C+D)^\perp = n-\dim(C+D) = \dim(C\cap D) = h\ge1 .
\]
So there are nonzero vectors $x\in C\cap D$ and $z\in(C+D)^\perp$. Neither of them is constant by assumption. By Lemma~\ref{lem:pair} and Lemma~\ref{lem:step}(b) there is a transposition $\tau$ with $\dim(C\cap\tau D) = h-1$. The pair $(C,\tau D)$ satisfies the same assumptions. By induction there are transpositions $\tau_1,\dots,\tau_{h-1}$ with $F^n = C\oplus\tau_1\cdots\tau_{h-1}(\tau D)$, and we put $\tau_h = \tau$. This proves~(a). It also shows that at most $h$ transpositions are needed in~(b). By Lemma~\ref{lem:step}(a), applied $m$ times, fewer than $h$ transpositions are not sufficient.
\end{proof}

\begin{remark}
The proof gives an efficient algorithm, which was asked for in Section~4 of~\cite{nnb}. First one checks the condition in Theorem~\ref{thm:pair}(a). Then in each step one computes nonzero vectors in $C\cap D$ and $(C+D)^\perp$ by Gaussian elimination and finds the pair $(i,j)$ as in Lemma~\ref{lem:pair}. For $D = C^\perp$ there are $\dim(C\cap C^\perp)\le n/2$ steps, so $O(n^4)$ operations in $F$ are sufficient.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorem~\ref{thm:lced}, its corollary, and Theorem~\ref{thm:pair} are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definition of LCED codes, the statement of Conjecture~1, and the proof that the conjecture implies the corollary come from the formalization of~\cite{nnb} in the repository \emph{formal-papers-2024}~\cite{fp}. The code is in the directory \path{lced-codes} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{8079fe9fcab1cd717f32c2595b52a61b6cf7d531}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem Lced.conjectureLCED : ConjectureLCED
theorem Lced.isLCED_iff [Nonempty i] (C : LinearCode F i) :
    IsLCED C <-> allOnes F i notin C inf C.euclideanDual
theorem Lced.isLeast_hull [DecidableEq i] [Nonempty i] {C : LinearCode F i}
    (hC : IsLCED C) :
    IsLeast {m | exists l : List (Equiv.Perm i), (forall t in l, t.IsSwap) /\
        l.length = m /\ IsLCP C (pm l.prod C.euclideanDual)}
      (finrank F (C inf C.euclideanDual : Submodule F (i -> F)))
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols. The type \texttt{i} is the finite set of coordinates, and \texttt{pm s D} is the code $D$ with its coordinates permuted by~\texttt{s}.) Theorem~\ref{thm:pair} is given by \texttt{Lced.exists\_isCompl\_iff} and \texttt{Lced.isLeast\_swaps}. The file \path{Proofs/Check/LcCheck.lean} runs \texttt{\#print axioms} on the seven main theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom. A Python script in the same directory checks Theorem~\ref{thm:pair} for all pairs of codes with $n\le5$ over $\mathbb F_2$ and $n\le4$ over~$\mathbb F_3$.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, OpenAlex, and GitHub, and with a web search. We found no earlier proof of Conjecture~1 of~\cite{nnb}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google, which reviewed the first version) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}